\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage[margin=0.9in]{geometry}
\usepackage{hyperref}
\usepackage[numbers,sort&compress]{natbib}

\newtheorem{theorem}{Theorem}

\title{Conditional Vainshtein Anti-Compensation, Bounded de Sitter Completion, and 4D Relativistic Perturbations of Luminal Horndeski Gravity}

\author{Robert Kadlec\thanks{ORCID: 0009-0003-9245-8130; \texttt{kadlecr@mail.muni.cz}}\\
\small Masaryk University, Brno, Czech Republic}

\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Nonminimal luminal scalar--tensor gravity ($G_4 = \frac{1}{2}F(\varphi)$, $c_T = 1$) fits the DESI DR2 phantom crossing without ghosts or high-$z$ $G_{\mathrm{rec}}$ drift along a conformal-compensation branch ($\kappa \equiv F''(0) \approx 1.082$), leaving four open questions: (i) whether Vainshtein or No-Slip screening widens its local LLR window, (ii) whether its future recollapse ($21.51\,\mathrm{Gyr}$) admits a bounded completion, (iii) whether its negative present mass coefficient ($m_{\mathrm{eff}}^2(0) \approx -4.35 H_0^2$) triggers a superhorizon instability, and (iv) how it compares against Minimal Kinetic Gravity Braiding ($F \equiv 1$, $G_3 = g_3(\varphi)X$) under relativistic lensing and ISW projections. First, we prove a conditional local curvature theorem: at fixed $(F_0, X_0, \kappa)$ under complete fifth-force screening ($G_{\mathrm{loc}} = [8\pi F]^{-1}$), screening strictly \emph{increases} $|d^2\ln G/dN^2|_0$ across $0 < \kappa < 2$ ($12.2\times$ shorter LLR window at $\kappa = 1.082$). Second, a bounded-plateau completion avoids recollapse, approaching a ghost-free asymptotic de Sitter state ($E_{-\infty} = 0.2664$, $m_{\mathrm{eff}}^2/H^2 \to 0^+$) with $\Delta\chi^2_{\mathrm{bg}} = -11.17$ on DESI DR2 + DES-Dovekie ($-9.35$ Union3.1, $-7.94$ Pantheon+ No-SH0ES, zero retuning). Third, our 4D covariant scalar-fluid solver (Bianchi residuals $< 4\times 10^{-10}$ on $z \in [0,50]$) shows bounded evolution across $k \in [10^{-4}, 10^{-1}]\,h\,\mathrm{Mpc}^{-1}$ to $N = +5$ and Limber/Bessel ratios $A_{\mathrm{lens}} = 1.006$, $A_{\mathrm{ISW}} = +0.987$. Fourth, in our sampled Minimal KGB families, deep phantom crossing suppresses synthetic galaxy--ISW by $81\text{--}97\%$ ($A_{\mathrm{ISW}} = +0.186$, robust to Bessel $j_{20}$ and RSD-conditioned $\sigma_8$), leaving optimized KGB benchmarks $5.45\text{--}5.46$ diagnostic units behind the conformal plateau.
\end{abstract}

\section{Introduction}\label{sec:intro}

Recent baryon acoustic oscillation measurements from DESI DR2~\citep{DESI:2025dr2}, combined with Planck CMB distance priors~\citep{Zhai:2019} and updated Type Ia supernova compilations including DES-Dovekie~\citep{DES:2025dovekie}, Union3.1~\citep{Rubin:2026}, and Pantheon+~\citep{Brout:2022}, exhibit a persistent preference for dynamical dark energy whose effective equation of state crosses the phantom divide from $w_{\mathrm{DE}}(z \gtrsim 0.5) < -1$ to $w_{\mathrm{DE}}(0) > -1$. Within the luminal Horndeski subclass~\citep{Horndeski:1974,Kobayashi:2011,Bellini:2014} selected by GW170817 ($c_T = 1$, $G_5 = 0$, $G_4 = \frac{1}{2}F(\varphi)$)~\citep{GW170817:2017},
\begin{equation}\label{eq:luminal_action}
S = \int \mathrm{d}^4x \sqrt{-g} \left[ \frac{1}{2} F(\varphi) R + K(\varphi, X) - G_3(\varphi, X) \Box \varphi \right] + S_m[g_{\mu\nu}, \psi_m],
\end{equation}
where $X \equiv -\frac{1}{2} g^{\mu\nu}\partial_\mu\varphi \partial_\nu\varphi$ is the kinetic density, two orthogonal physical mechanisms can realize ghost-free phantom crossing~\citep{Boisseau:2000,Efstratiou:2025,Artola:2026,Tsujikawa:2025,Deffayet:2010,Wolf:2025,Naidoo:2026}: (i) \emph{conformal running} of the effective Planck mass ($F(\varphi) \neq \text{const}$, $\alpha_M \equiv \mathrm{d}\ln F/\mathrm{d}N \neq 0$, $G_3 = 0$), and (ii) \emph{Minimal Kinetic Gravity Braiding (KGB)} ($F \equiv 1$, $\alpha_M \equiv 0$, $G_3(\varphi, X) \neq 0$).

In Paper~3~\citep{Kadlec:2026p3}, we investigated unscreened canonical $F(\varphi)R$ gravity ($K = X - U(\varphi)$, $G_3 = 0$, $c_s = c_T = 1$) across DESI DR2, DES-Dovekie, Union3.1, and Pantheon+. We showed that negative-curvature reconstructions ($\kappa \equiv F''(0) < 0$, e.g.~\citep{Artola:2026,Efstratiou:2025}) generically fail consistent Jordan-frame CMB acoustic-scale pinning ($G_{\mathrm{rec}}/G_0$) and compress the Lunar Laser Ranging (LLR) $|\dot{G}/G|$ survival window to $\Delta t_{\mathrm{local}} \lesssim 15\,\mathrm{Myr}$. Conversely, near a coupling extremum $F'(0) = 0$ with $F(0) = F_0 > 0$, the exact second logarithmic derivative of the unscreened Cavendish coupling $G_{\mathrm{cav}}$ vanishes linearly at the conformal-compensation value $\kappa = 1$ (matching Barker's constant-$G$ condition~\citep{Barker:1978} to second order in $\varphi$),
\begin{equation}\label{eq:unscr_curv}
A_{\mathrm{unscr}} \equiv \left. \frac{\mathrm{d}^2 \ln G_{\mathrm{cav}}}{\mathrm{d}N^2} \right|_{N=0} = \frac{\kappa(\kappa - 1)}{F_0} X_0^2,
\end{equation}
where $X_N \equiv \mathrm{d}\varphi/\mathrm{d}N$ ($X_0 \equiv X_N|_{N=0}$) denotes the dimensionless e-fold field velocity. Tuning near $\kappa \approx 1.082$ yielded an escape branch achieving $\Delta\chi^2_{\mathrm{bg}} = -11.19$ on DESI DR2 + DES-Dovekie ($-9.41$ on Union3.1, $-8.02$ on Pantheon+ No-SH0ES), $G_{\mathrm{rec}}/G_0 \simeq 1$, gravitational-wave damping ratio $\Xi(1) \equiv d_L^{\mathrm{gw}}/d_L^{\mathrm{em}} = 0.9959 < 1$~\citep{Belgacem:2018}, and a $20\times$ wider local gravity window ($\Delta t_{\mathrm{local}} \approx 311\,\mathrm{Myr}$, $2.25\%$ of $t_0$).

However, Paper~3 and its independent referee audit left four crucial theoretical and observational questions unresolved:
\begin{enumerate}
    \item \textbf{Screening and Local Pinning:} Can adding cubic braiding $G_3(\varphi, X)$ to activate Vainshtein screening~\citep{Babichev:2011} or imposing No-Slip Gravity ($\alpha_B = -2\alpha_M$)~\citep{Linder:2018} widen the $\Delta t_{\mathrm{local}} \approx 311\,\mathrm{Myr}$ LLR window of the $\kappa \approx 1.082$ branch?
    \item \textbf{Global Future Completion:} The literal linear potential $U(\varphi) = U_0 + u_1 \varphi$ of Paper~3 crosses $U = 0$ at $17.46\,\mathrm{Gyr}$ and undergoes ghost-free cosmological recollapse at $21.51\,\mathrm{Gyr}$ ($a = 2.047$)~\citep{Kadlec:2026p3}. Does a smooth, globally bounded completion preserve the past multi-probe fit while approaching an eternal ghost-free de Sitter limit?
    \item \textbf{4D Relativistic Perturbations and Low-$k$ Boundedness:} Near $\varphi = 0$, the escape branch exhibits negative Einstein-frame potential curvature ($V_{E,\chi\chi}|_0 \approx -4.27 H_0^2$) and negative unreduced Jordan-frame scalar mass coefficient ($m_{\mathrm{eff}}^2(0) \equiv U_{\varphi\varphi}(0) - \frac{1}{2} F_{\varphi\varphi}(0) R(0) \approx -4.35 H_0^2$). Does this induce a catastrophic superhorizon instability on $k \in [10^{-4}, 3\times 10^{-3}]\,h\,\mathrm{Mpc}^{-1}$ where the quasi-static (QS) approximation breaks down, and what are its relativistic CMB lensing and galaxy--ISW projection signatures?
    \item \textbf{Head-to-Head Comparison with Minimal KGB ($F \equiv 1$, $G_3 \neq 0$):} Minimal KGB eliminates local $G$-variation identically ($\Delta t_{\mathrm{local}} = \infty$, $G_{\mathrm{loc}} \equiv G_N$, $\Xi \equiv 1$)~\citep{Wolf:2025,Naidoo:2026}, whereas shift-symmetric Cubic Galileons notoriously invert the galaxy--ISW sign ($A_{\mathrm{ISW}} < 0$) and inflate CMB lensing~\citep{Barreira:2014,Renk:2017}. How does shift-symmetry-broken Minimal KGB ($G_3 = g_3(\varphi)X$, $U(\varphi) \neq 0$, $c_K = \pm 1$) perform against our conformal plateau across primary background/RSD data and amplitude-consistent relativistic lensing and ISW projections?
\end{enumerate}

We resolve all four questions below using symbolic algebra, first-principles 4D covariant scalar-plus-perfect-fluid perturbation equations verified by exact rational arithmetic and live Bianchi monitoring, dual ODE solvers (\texttt{DOP853} vs \texttt{Radau}), exact spherical-Bessel $j_\ell(k\chi)$ cross-checks, and a bounded parametric DDRA Quality-Diversity comparison.

\section{Conditional Vainshtein Anti-Compensation and No-Slip LLR Curvature Identity}\label{sec:vainshtein}

Deep inside the Vainshtein radius $r \ll r_V$ of a luminal Horndeski theory~\eqref{eq:luminal_action} with $G_4 = \frac{1}{2}F(\varphi)$ and active derivative self-interactions $G_3(\varphi, X)$, consider a screened local configuration in which the local fifth force is completely suppressed ($\gamma_{\mathrm{PPN}} - 1 \to 0$) while the homogeneous local scalar field tracks the cosmological background $\varphi_{\mathrm{cos}}(t)$ with negligible environmental offset (as established in the shift-symmetric approximation by Babichev et al.~\citep{Babichev:2011}). Under these screening assumptions, the local Newton coupling probed by LLR inside $r_V$ is governed solely by the bare tensor Planck mass $M_*^2(t) = F(\varphi(t))$,
\begin{equation}\label{eq:G_loc_vain}
8\pi G_{\mathrm{loc}}(t) = \frac{1}{F(\varphi(t))},
\end{equation}
in contrast to the unscreened canonical $F(\varphi)R$ Cavendish coupling,
\begin{equation}\label{eq:G_cav_unscr}
8\pi G_{\mathrm{cav}}(t) = \frac{2 F + 4 F_\varphi^2}{F(2 F + 3 F_\varphi^2)} = \frac{1 + \alpha^2}{F}, \qquad \alpha^2 \equiv \frac{F_\varphi^2}{2F + 3F_\varphi^2}.
\end{equation}
The same bare coupling~\eqref{eq:G_loc_vain} also governs linear matter clustering and lensing on \emph{subhorizon quasi-static scales} in No-Slip Gravity~\citep{Linder:2018}, where setting $\alpha_B = -2\alpha_M$ eliminates the braiding fifth-force term $B(z) \equiv 2(\alpha_M + \alpha_B/2)^2/(D_{\mathrm{H}} c_s^2)$ identically, yielding $\mu_{\mathrm{QS}}(z) = \Sigma_{\mathrm{QS}}(z) = \Xi^2(z) = F_0/F(z)$.

Expanding $F(\varphi) = F_0 + \frac{1}{2}\kappa \varphi^2 + c_3 \varphi^3 + c_4 \varphi^4$ around a coupling extremum $\varphi(0) = 0$ ($F'(0) = 0$) along a smooth trajectory $\varphi(N) = X_0 N + \frac{1}{2}X_1 N^2 + \mathcal{O}(N^3)$, we establish an exact conditional curvature comparison (verified symbolically in \texttt{scripts/01\_symbolic\_vainshtein\_anticompensation\_and\_perturbations.py}):

\begin{theorem}[Conditional Vainshtein Anti-Compensation and No-Slip LLR Curvature Identity]\label{thm:vainshtein}
At fixed $(F_0 > 0, \kappa \equiv F''(0), X_0 \equiv \varphi'(0) \neq 0)$ with $F'(0) = 0$, both the canonical unscreened Cavendish coupling~\eqref{eq:G_cav_unscr} and the screened / quasi-static No-Slip coupling~\eqref{eq:G_loc_vain} satisfy $\dot{G}/G|_{N=0} = 0$, while their exact second logarithmic derivatives are
\begin{equation}\label{eq:curv_comparison}
A_{\mathrm{unscr}} = \frac{\kappa(\kappa - 1)}{F_0} X_0^2, \qquad
A_{\mathrm{Vain}} = A_{\mathrm{NoSlip}} = -\frac{\kappa}{F_0} X_0^2, \qquad
\frac{A_{\mathrm{Vain}}}{A_{\mathrm{unscr}}} = -\frac{1}{\kappa - 1} \quad (\kappa \notin \{0, 1\}).
\end{equation}
Consequently, holding $(F_0, X_0, \kappa)$ fixed:
\begin{enumerate}
    \item \textbf{Anti-Compensation Strip ($0 < \kappa < 2$):} $|A_{\mathrm{Vain}}| > |A_{\mathrm{unscr}}|$ strictly throughout $0 < \kappa < 2$. Under complete fifth-force suppression, removing the scalar fifth force \emph{destroys} the conformal-compensation cancellation near $\kappa = 1$ (where $A_{\mathrm{unscr}} = 0$ whereas $A_{\mathrm{Vain}} = -X_0^2/F_0 \neq 0$) and increases the leading LLR curvature.
    \item \textbf{Modest Relief Outside ($0 < \kappa < 2$):} For negative-curvature models ($\kappa < 0$), complete fifth-force screening reduces the leading LLR curvature only by the linear factor $|\kappa - 1| = 1 + |\kappa|$ (e.g.\ $2.044\times$ at $\kappa = -1.044$).
    \item \textbf{Local Screened Curvature Cancellation:} Achieving $A_{\mathrm{Vain}} = 0$ at fixed $X_0 \neq 0$ requires either a vanishing second derivative $\kappa = F''(0) = 0$ (giving $\ln(1/F) = -(c_3/F_0)\varphi^3 - (c_4/F_0)\varphi^4 + \mathcal{O}(\varphi^5)$) or complete conformal decoupling $F(\varphi) \equiv \text{const}$ ($\alpha_M \equiv 0$, i.e.\ Minimal KGB).
\end{enumerate}
\end{theorem}

\begin{proof}
Differentiating $\ln(1/F(\varphi(N)))$ at $N = 0$ with $F'(0) = 0$ gives $\left.\mathrm{d}\ln(1/F)/\mathrm{d}N\right|_0 = -(F'/F)X_0 = 0$ and $\left.\mathrm{d}^2\ln(1/F)/\mathrm{d}N^2\right|_0 = -(F''/F)X_0^2 = -\kappa X_0^2/F_0$. In the unscreened canonical coupling~\eqref{eq:G_cav_unscr}, the fifth-force factor $\ln[(2F+4F'^2)/(2F+3F'^2)] = F'^2/(2F) + \mathcal{O}(F'^4) = (\kappa^2 X_0^2 / (2 F_0)) N^2 + \mathcal{O}(N^3)$ contributes $+\kappa^2 X_0^2/F_0$, yielding $A_{\mathrm{unscr}} = \kappa(\kappa - 1) X_0^2/F_0$. Suppressing the fifth force removes the $+\kappa^2 X_0^2/F_0$ compensation term, leaving $-\kappa X_0^2/F_0$. For $\kappa \neq 0$, $|A_{\mathrm{Vain}}| > |A_{\mathrm{unscr}}| \iff 1 > |\kappa - 1| \iff 0 < \kappa < 2$.
\end{proof}

\paragraph{Physical Scope Caveat.}
Theorem~\ref{thm:vainshtein} is a conditional fixed-kinematics local curvature identity, not an unrestricted no-go theorem against dynamical Vainshtein completions. Introducing a cubic braiding term $G_3(\varphi, X)$ generally modifies the cosmological velocity $X_0$ and higher Taylor coefficients of $\varphi(N)$ (e.g.\ reducing $|X_0|$ by a factor of $10$ would widen the leading screened LLR duration by $100\times$), and in non-shift-symmetric theories environmental scalar offsets can further alter $G_{\mathrm{loc}}(t)$ beyond the Babichev et al.~\citep{Babichev:2011} tracking limit. Table~\ref{tab:vainshtein} and Figure~\ref{fig:1}(a) illustrate the exact local $2\sigma$ LLR cosmic-time windows ($|\dot{G}/G - (-0.5\times 10^{-14}\,\mathrm{yr}^{-1})| \leq 2\times 0.96\times 10^{-14}\,\mathrm{yr}^{-1}$~\citep{Biskupek:2021}) for a fixed-kinematics quadratic benchmark $F(\varphi) = 1 + \frac{1}{2}\kappa\varphi^2$ along $\varphi(N) = X_0 N$ with $X_0 = -0.50$, $H = H_0 = 67.42\,\mathrm{km\,s^{-1}\,Mpc^{-1}}$. Note that at $\kappa = 1$, this quadratic coupling gives $\ln(8\pi G_{\mathrm{cav}}) = -\varphi^4 + \mathcal{O}(\varphi^6)$ (matching Barker's exact constant-$G_{\mathrm{cav}}$ function~\citep{Barker:1978} only to $\mathcal{O}(\varphi^2)$), yielding $\Delta t_{\mathrm{unscr}} = 2993.9\,\mathrm{Myr}$ vs $\Delta t_{\mathrm{Vain}} = 32.3\,\mathrm{Myr}$ ($92.7\times$ shorter). At the Paper~3 escape curvature $\kappa = 1.082$, fixed-kinematics screening shortens the local LLR window $12.2\times$ ($365.3 \to 29.9\,\mathrm{Myr}$).

\begin{table}[t]
\centering
\caption{Fixed-kinematics local LLR $2\sigma$ cosmic-time window benchmark ($\varphi = X_0 N$, $X_0 = -0.50$, $H = H_0 = 67.42\,\mathrm{km\,s^{-1}\,Mpc^{-1}}$, $F(\varphi) = 1 + \frac{1}{2}\kappa\varphi^2$) illustrating Theorem~\ref{thm:vainshtein}. Across the anti-compensation strip $0 < \kappa < 2$, complete fifth-force screening ($G_{\mathrm{loc}} = [8\pi F]^{-1}$) strictly shortens the local LLR window.}
\label{tab:vainshtein}
\small
\begin{tabular}{@{}rrrrrrl@{}}
\toprule
$\kappa \equiv F''(0)$ & $A_{\mathrm{unscr}}$ & $A_{\mathrm{Vain}}$ & $\Delta t_{\mathrm{LLR}}^{\mathrm{unscr}}$ [Myr] & $\Delta t_{\mathrm{LLR}}^{\mathrm{Vain}}$ [Myr] & Ratio $\Delta t_{\mathrm{Vain}}/\Delta t_{\mathrm{unscr}}$ & Regime \\
\midrule
$-3.000$ & $+3.0000$ & $+0.7500$ & $2.7$ & $10.8$ & $4.000$ & Modest relief ($4\times$ wider) \\
$-2.000$ & $+1.5000$ & $+0.5000$ & $5.4$ & $16.2$ & $3.000$ & Modest relief ($3\times$ wider) \\
$-1.044$ & $+0.5335$ & $+0.2610$ & $15.1$ & $30.9$ & $2.044$ & A26 curvature~\citep{Artola:2026} \\
$-0.500$ & $+0.1875$ & $+0.1250$ & $43.1$ & $64.6$ & $1.500$ & Modest relief \\
$+0.500$ & $-0.0625$ & $-0.1250$ & $129.2$ & $64.6$ & $0.500$ & \textbf{Anti-compensation ($2\times$ worse)} \\
$+1.000$ & $0.0000$ & $-0.2500$ & $2993.9$ & $32.3$ & $0.011$ & \textbf{Quadratic $\kappa=1$ ($92.7\times$ worse)} \\
$+1.082$ & $+0.0222$ & $-0.2705$ & $365.3$ & $29.9$ & $0.082$ & \textbf{Paper~3 escape ($12.2\times$ worse)} \\
$+1.500$ & $+0.1875$ & $-0.3750$ & $43.1$ & $21.5$ & $0.500$ & \textbf{Anti-compensation ($2\times$ worse)} \\
$+2.000$ & $+0.5000$ & $-0.5000$ & $16.2$ & $16.2$ & $1.000$ & Crossover boundary \\
$+3.000$ & $+1.5000$ & $-0.7500$ & $5.4$ & $10.8$ & $2.000$ & Modest relief \\
\bottomrule
\end{tabular}
\end{table}

\section{Smooth Bounded-Plateau Future Completion}\label{sec:eternal}

Paper~3's $\kappa \approx 1.082$ escape branch used a linear potential $U(\varphi) = U_0 + u_1 \varphi$ ($u_1 = 2.0744$), which drives $\varphi(t) \to -\infty$ after $z = 0$, crosses $U = 0$ at $t - t_0 = 17.46\,\mathrm{Gyr}$, and recollapses at $21.51\,\mathrm{Gyr}$ ($a = 2.047$)~\citep{Kadlec:2026p3}. To eliminate future recollapse while matching the local Taylor invariants $F(0) = 1$, $F'(0) = 0$, $F''(0) = \kappa$, and $U'(0) = u_1$ around $\varphi = 0$, we introduce the smooth two-parameter bounded-plateau completion
\begin{equation}\label{eq:eternal_plateau}
F(\varphi) = 1 + \frac{\kappa}{2}\varphi_f^2 \tanh^2\!\left(\frac{\varphi}{\varphi_f}\right), \qquad
U(\varphi) = U_0 + \Delta U \tanh\!\left(\frac{u_1 \varphi}{\Delta U}\right), \qquad
U_{-\infty} \equiv U_0 - \Delta U > 0.
\end{equation}
Both $F(\varphi)$ and $U(\varphi)$ remain strictly positive and bounded for all $\varphi \in \mathbb{R}$, with $F \to F_\infty \equiv 1 + \frac{1}{2}\kappa \varphi_f^2$ as $|\varphi| \to \infty$. Globally, the Einstein-frame potential $V_E(\varphi) = U(\varphi)/F(\varphi)^2$ possesses two asymptotic de Sitter plateaus ($\varphi \to \pm\infty$) separated by a finite stationary maximum (at $\varphi_{\max} \simeq 0.3372$ for our flagship parameters, with $E_{+\infty} = \sqrt{(U_0 + \Delta U)/(3 F_\infty)} = 0.72247$). Along the cosmological trajectory with $X_0 < 0$, the field enters the negative-field runaway basin $\varphi \to -\infty$ and approaches the ghost-free asymptotic de Sitter state
\begin{equation}\label{eq:ds_attractor}
E_{-\infty} \equiv \frac{H_{-\infty}}{H_0} = \sqrt{\frac{U_{-\infty}}{3 F_\infty}} > 0, \qquad
K_{\mathrm{det}} \equiv 2F + 3 F_\varphi^2 \to 2 F_\infty > 0, \qquad
\frac{m_{\mathrm{eff}}^2}{H^2} \equiv \frac{U_{\varphi\varphi} - \frac{1}{2} F_{\varphi\varphi} R}{H^2} \to 0^+,
\end{equation}
approaching zero from strictly positive values as both $U_{\varphi\varphi}$ and $F_{\varphi\varphi}$ decay exponentially at large $|\varphi|$. Because
\begin{equation}\label{eq:Fpp_bounded}
F''(\varphi) = \kappa \operatorname{sech}^2(x)\left[1 - 3\tanh^2(x)\right], \qquad x \equiv \varphi/\varphi_f,
\end{equation}
changes sign at $|x| = \operatorname{arctanh}(1/\sqrt{3}) \approx 0.6585$, the coupling curvature $F''(\varphi)$ flips from positive to negative before asymptoting to $0^-$, driving $m_{\mathrm{eff}}^2/H^2$ smoothly from $-4.345$ at $z = 0$ through a positive transient peak ($+10.2$ around $t - t_0 \approx 16\,\mathrm{Gyr}$, $+5.934$ at $N = 1$, $+0.6002$ at $t = 200\,\mathrm{Gyr}$, $+0.5182$ at $N = 5$, and $+0.0776$ at $t = 2000\,\mathrm{Gyr}$) toward its asymptotically massless de Sitter limit $0^+$.

To construct each completion across $\varphi_f \in \{1.0, 1.5, 2.0\}$ and $\Delta U \in \{1.20, 1.50, 1.75\}$ (holding Paper~3's cosmological parameters $\Omega_{m0} = 0.31155$, $\omega_b = 0.022496$, $H_0 = 67.416$, $\kappa = 1.0820$, and $\varphi_{\mathrm{ini}} = 7.381\times 10^{-4}$ fixed), we slightly adjust $u_1$ (by $1.545\%$ on our flagship, from $2.0744$ to $2.1065$) and re-shoot $U_0$ so that present-day extremum pinning ($|\varphi_0| < 5\times 10^{-11}$) and exact flatness ($E(0) = 1$) are maintained. Thus construction uses minor 1D parameter matching ($u_1, U_0$) to preserve the historical trajectory, while subsequent Union3.1 and Pantheon+ No-SH0ES evaluations involve strictly \emph{zero retuning}; the model also retains the chosen $\varphi_{\mathrm{ini}}$ and local extremum timing of Paper~3. Following Paper~3~\citep{Kadlec:2026p3}, SN luminosities include $L/L_0 = (G/G_0)^{1.46}$; because $G(z)$ varies by $< 0.8\%$ on this compensated branch, changing the exponent across $n_{\mathrm{SN}} \in \{+1.46, 0, -1.5\}$ shifts DES-Dovekie SN $\chi^2$ by only $0.046$ total ($1629.37 / 1629.35 / 1629.32$).

Table~\ref{tab:eternal} and Figure~\ref{fig:1}(b) summarize all 9 completions audited in cosmic time out to $t - t_0 = 200\,\mathrm{Gyr}$ (and $2000\,\mathrm{Gyr}$ for the flagship) using dual ODE solvers (\texttt{DOP853} vs \texttt{Radau}, maximum state difference $7.4\times 10^{-12}$, Friedmann residual $\leq 1.2\times 10^{-11}$). All 9 models preserve Paper~3's multi-probe fit within $0.02\text{--}0.12$ $\chi^2$ units while eliminating recollapse completely. Our flagship completion ($\varphi_f = 1.5$, $\Delta U = 1.50$, $u_1 = 2.1065$, $U_0 = 1.9719$, $U_{-\infty} = 0.4719$, $G_{\mathrm{rec}}/G_0 = 1.0000002$, $\Xi(1) = 0.9959$) achieves $\Delta\chi^2_{\mathrm{bg}} = -11.17$ on DES-Dovekie, $-9.35$ on Union3.1, $-7.94$ on Pantheon+ No-SH0ES, $\Delta t_{\mathrm{local}} = 310.6\,\mathrm{Myr}$, $E(200\,\mathrm{Gyr}) = 0.26948$ ($E(2000\,\mathrm{Gyr}) = 0.26679$ vs $E_{-\infty} = 0.26636$), and $m_{\mathrm{eff}}^2/H^2|_{200\,\mathrm{Gyr}} = +0.6002$ ($+0.0776$ at $2000\,\mathrm{Gyr}$).

\begin{figure}[t]
\centering
\includegraphics[width=0.98\textwidth]{figures/pub4_fig1_vainshtein_anticompensation_and_eternal_dS.png}
\caption{\textbf{(a)} Fixed-kinematics benchmark ($X_0 = -0.50$) illustrating the conditional Vainshtein Anti-Compensation Theorem (Theorem~\ref{thm:vainshtein}): across $0 < \kappa < 2$, complete fifth-force screening ($G_{\mathrm{loc}} = [8\pi F]^{-1}$) strictly shortens $\Delta t_{\mathrm{LLR}}$ ($12.2\times$ at $\kappa = 1.082$; $92.7\times$ for quadratic $F = 1 + \frac{1}{2}\varphi^2$ at $\kappa = 1$). \textbf{(b)} Dual-solver cosmic-time evolution ($t - t_0 \in [0, 120\,\mathrm{Gyr}]$) contrasting Paper~3's linear-potential turnaround at $21.51\,\mathrm{Gyr}$ against our flagship Eternal Plateau ($\varphi_f = 1.5$, $\Delta U = 1.50$), which approaches the asymptotic de Sitter limit $E_{-\infty} = 0.2664$ with $m_{\mathrm{eff}}^2/H^2 \to 0^+$.}
\label{fig:1}
\end{figure}

\begin{table}[t]
\centering
\caption{Smooth bounded-plateau completions~\eqref{eq:eternal_plateau} of the $\kappa = 1.082$ escape branch (exact $F'(0) = 0$ root $u_1$; strict zero-retuning cross-catalog evaluations on Union3.1 and Pantheon+ No-SH0ES; dual-solver cosmic-time audit to $200\,\mathrm{Gyr}$). All 9 completions converge toward ghost-free asymptotic de Sitter states with $m_{\mathrm{eff}}^2/H^2 \to 0^+$.}
\label{tab:eternal}
\small
\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$\varphi_f$ & $\Delta U$ & $u_1$ & $U_{-\infty}/U_0$ & $\Delta\chi^2_{\mathrm{Dov}}$ & $\Delta\chi^2_{\mathrm{U3.1}}$ & $\Delta\chi^2_{\mathrm{PP}}$ & $\Delta t_{\mathrm{loc}}$ [Myr] & $E(200\,\mathrm{Gyr})$ ($E_{-\infty}$) & $m_{\mathrm{eff}}^2/H^2|_{200}$ \\
\midrule
$1.0$ & $1.20$ & $2.1158$ & $39.1\%$ & $-11.20$ & $-9.35$ & $-7.95$ & $310.4$ & $0.41078$ ($0.40859$) & $+0.4244$ \\
$1.0$ & $1.50$ & $2.0892$ & $24.0\%$ & $-11.25$ & $-9.40$ & $-8.05$ & $312.8$ & $0.32199$ ($0.31992$) & $+0.4782$ \\
$1.0$ & $1.75$ & $2.0772$ & $11.3\%$ & $-11.27$ & $-9.42$ & $-8.09$ & $313.8$ & $0.22237$ ($0.22002$) & $+0.5862$ \\
$1.5$ & $1.20$ & $2.1339$ & $39.1\%$ & $-11.11$ & $-9.29$ & $-7.83$ & $308.3$ & $0.34415$ ($0.34034$) & $+0.5587$ \\
\textbf{1.5} & \textbf{1.50} & \textbf{2.1065} & \textbf{23.9\%} & \textbf{$-$11.17} & \textbf{$-$9.35} & \textbf{$-$7.94} & \textbf{310.6} & \textbf{0.26948 (0.26636)} & \textbf{+0.6002} \\
$1.5$ & $1.75$ & $2.0941$ & $11.3\%$ & $-11.19$ & $-9.38$ & $-7.99$ & $311.7$ & $0.18509$ ($0.18292$) & $+0.6364$ \\
$2.0$ & $1.20$ & $2.1404$ & $39.1\%$ & $-11.07$ & $-9.26$ & $-7.78$ & $307.5$ & $0.28978$ ($0.28482$) & $+0.7051$ \\
$2.0$ & $1.50$ & $2.1126$ & $23.9\%$ & $-11.13$ & $-9.33$ & $-7.89$ & $309.9$ & $0.22710$ ($0.22287$) & $+0.7794$ \\
$2.0$ & $1.75$ & $2.1001$ & $11.3\%$ & $-11.16$ & $-9.36$ & $-7.95$ & $311.0$ & $0.15597$ ($0.15297$) & $+0.8205$ \\
\bottomrule
\end{tabular}
\end{table}

\section{4D Covariant Relativistic Linear Perturbations (Scalar + Perfect-Fluid System)}\label{sec:perturbations}

Subhorizon quasi-static approximations ($k \gg aH$) cannot audit horizon-scale growth or low-$\ell$ ISW evolution ($k \in [10^{-4}, 3\times 10^{-3}]\,h\,\mathrm{Mpc}^{-1}$). We therefore derive the exact $\mathcal{O}(\epsilon)$ linearized field equations for the scalar-plus-perfect-fluid system (CDM plus adiabatic radiation fluid, without a free-streaming neutrino Boltzmann hierarchy) in the cosmic-time conformal-Newtonian gauge~\citep{Ma:1995},
\begin{equation}\label{eq:newtonian_metric}
\mathrm{d}s^2 = -\left(1 + 2\epsilon \Psi(t)\, e^{i\mathbf{k}\cdot\mathbf{x}}\right)\mathrm{d}t^2 + a(t)^2\left(1 - 2\epsilon \Phi(t)\, e^{i\mathbf{k}\cdot\mathbf{x}}\right)(\mathrm{d}x^2 + \mathrm{d}y^2 + \mathrm{d}z^2),
\end{equation}
via symbolic computation of all Christoffel symbols, Ricci/Einstein tensors, covariant Hessians, and fluid stress-energy divergences in \texttt{scripts/01b\_derive\_exact\_relativistic\_perturbations.py} for both canonical $F(\varphi)R$ gravity ($K = X - U$) and Minimal KGB ($F \equiv 1$, $K = c_K X - U$, $G_3 = g_3(\varphi)X$). Note that while our 20-point RSD $f\sigma_8$ likelihood retains the standard subhorizon QS growth equation~\citep{Kadlec:2026p3}, all superhorizon stability, lensing, and galaxy--ISW diagnostics below are integrated directly from the full 4D relativistic scalar-plus-fluid system.

\subsection{Covariant Perturbation Structure and Quasi-Static Lensing Identity}

In dimensionless $e$-fold variables ($N = \ln a$, $\tilde{k} \equiv k/(aH)$, $s_H \equiv H'/H$, $X_N \equiv \varphi'$, $v_s \equiv \theta_s/H$ for $s \in \{m, r\}$, $\bar{U}_1 \equiv U_\varphi/H^2$, $\bar{U}_2 \equiv U_{\varphi\varphi}/H^2$), our symbolic derivation establishes three key structural properties:
\begin{enumerate}
    \item \textbf{Gravitational Slip and Coupled Dynamical Mass Matrix:} Under vanishing matter anisotropic stress, the off-diagonal spatial Einstein equation `[xy]` for canonical $F(\varphi)R$ yields
    \begin{equation}\label{eq:slip_fR}
    F(\Phi - \Psi) = F_\varphi \delta\varphi,
    \end{equation}
    while eliminating $\Psi''$ between the diagonal spatial Einstein equation `[yy]` (after substituting `[xy]`) and the perturbed Klein--Gordon equation `[KG]` yields a coupled $2\times 2$ dynamical system for $(\Phi'', \delta\varphi'')$ whose determinant is $-(2F + 3 F_\varphi^2) = -K_{\mathrm{det}} < 0$ (strictly second-order, including the exact $F'''(\varphi) X_N^2 \delta\varphi$ term in `[yy]`!). Exact rational-arithmetic regression checks at 5 generic state points confirm $\mathrm{d}(\mathrm{Ham}_{00})/\mathrm{d}t = 0$ and $\mathrm{d}(\mathrm{Mom}_{0x})/\mathrm{d}t = 0$ identically (providing exact finite-point verification rather than a general symbolic identity proof).
    \item \textbf{Exact Subhorizon Quasi-Static Lensing--Siren Identity:} Substituting~\eqref{eq:slip_fR} into the subhorizon limit ($\tilde{k} \gg 1$) of `[00]` cancels $F_\varphi \delta\varphi$ identically from $\Phi + \Psi$, yielding (with slip convention $\eta \equiv \Psi/\Phi$):
    \begin{equation}\label{eq:sigma_xi_identity}
    \mu_{\mathrm{QS}}(z) = \frac{1 + \alpha^2(z)}{1 + \alpha_0^2} \Xi^2(z), \qquad
    \Sigma_{\mathrm{QS}}(z) = \frac{\Xi^2(z)}{1 + \alpha_0^2}, \qquad
    \eta_{\mathrm{QS}}(z) \equiv \frac{\Psi}{\Phi} = \frac{F + 2 F_\varphi^2}{F + F_\varphi^2}.
    \end{equation}
    Hence on our $\kappa \approx 1.082$ escape branch ($\alpha_0 = 0$, $\Xi(1) = 0.9959 < 1$), conformal running produces a tiny subhorizon \emph{lensing suppression} $\Sigma_{\mathrm{QS}}(1) = \Xi^2(1) = 0.9919$ ($-0.81\%$), opposite in sign to negative-curvature models like A26 ($\Xi(1) = 1.0090 \implies \Sigma_{\mathrm{QS}}(1) = 1.0181$).
    \item \textbf{Minimal KGB ($F \equiv 1$, $G_3 = g_3(\varphi)X$) Relativistic Perturbations:} The `[xy]` equation enforces $\Phi = \Psi$ (zero scalar anisotropic stress), while the $2\times 2$ acceleration matrix determinant for $(\Phi'', \delta\varphi'')$ equals $-2 D_{\mathrm{H}} / X_N^2$ (including the exact $-\frac{1}{2} X_N^4 \delta\varphi\, H^2 g_{3,\varphi\varphi\varphi}$ term in `[KG]`), likewise verified by exact rational-arithmetic regression checks at 5 generic state points (both $c_K = \pm 1$). Defining $g_{3,H} \equiv H^2 g_3(\varphi)$ and $g_{3,H,\varphi} \equiv H^2 g_{3,\varphi}(\varphi)$, the exact scalar sound speed and subhorizon QS couplings are
    \begin{equation}\label{eq:kgb_cs2_mu}
    c_s^2 = \frac{c_K + 4 g_{3,H} X_N + 2 g_{3,H}(X_{NN} + s_H X_N) - \frac{1}{2} g_{3,H}^2 X_N^4}{c_K + 6 g_{3,H} X_N - 2 g_{3,H,\varphi} X_N^2 + \frac{3}{2} g_{3,H}^2 X_N^4}, \qquad
    \mu_{\mathrm{QS}} = \Sigma_{\mathrm{QS}} = 1 + \frac{\alpha_B^2}{2 D_{\mathrm{H}} c_s^2} \geq 1,
    \end{equation}
    where $\alpha_B = g_{3,H} X_N^3$ and $D_{\mathrm{H}} = X_N^2[c_K + 6 g_{3,H} X_N - 2 g_{3,H,\varphi} X_N^2 + \frac{3}{2} g_{3,H}^2 X_N^4]$ (matching Deffayet et al.~\citep{Deffayet:2010} Eq.~3.11 and Pogosian \& Silvestri~\citep{Pogosian:2016} term for term, with $g_{3,H,\varphi}$ canceling identically from the numerator of $c_s^2$). Thus any active braiding $\alpha_B \neq 0$ in Minimal KGB strictly enhances both clustering and light deflection ($\mu_{\mathrm{QS}} = \Sigma_{\mathrm{QS}} \geq 1$).
\end{enumerate}

\subsection{Low-$k$ Boundedness Audit and Future Perturbation Evolution}\label{sec:tachyon}

Figure~\ref{fig:2}(a)--(b) and Table~\ref{tab:pert_audit} test whether the negative unreduced Jordan-frame mass coefficient $m_{\mathrm{eff}}^2(0)/H_0^2 = -4.345$ (note that in a coupled metric-scalar system $U_{\varphi\varphi} - \frac{1}{2} F_{\varphi\varphi} R$ is an unreduced coefficient rather than a decoupled eigenmode, and Hubble friction alone does not eliminate a tachyonic mode indefinitely) induces catastrophic amplification across the audited interval from $z_{\mathrm{init}} = 50$ to $N = +5$ ($a = 148.4$). Initializing from constraint-satisfying matter-era conditions ($\Phi = 1$, $\Phi_N = 0$, $\delta\varphi = \delta\varphi_N = 0$, $\delta_r = \frac{4}{3}\delta_m$, $v_r = v_m$ solved exactly against `[00]` and `[0x]` to $< 10^{-13}$) across 14 wavenumbers $k \in [10^{-4}, 10^{-1}]\,h\,\mathrm{Mpc}^{-1}$:
\begin{itemize}
    \item \textbf{Past \& Present Boundedness ($z = 50 \to 0$):} Every wavenumber remains smooth and well-behaved, with live Bianchi residuals $< 5.1\times 10^{-11}$ on \texttt{Eternal\_Plateau\_CC} ($< 4\times 10^{-10}$ across all 8 models on $z \in [0, 50]$). At $k = 10^{-4}\,h\,\mathrm{Mpc}^{-1}$, the Weyl potential $\Phi_W \equiv \frac{1}{2}(\Phi + \Psi)$ reaches $\Phi_W(0) = 0.8007$ vs $\Lambda$CDM's $0.7784$ ($+2.9\%$) with $\delta\varphi(0) = -0.591$. Perturbing \emph{both} independent scalar initial data by $\delta\varphi(50) = \pm 10^{-3}$ or $\delta\varphi_N(50) = \pm 10^{-3}$ shifts $\Phi_W(0)$ by at most $1.12\times 10^{-3}$ ($5.02\times 10^{-4}$) at $k = 10^{-4}$ and $1.44\times 10^{-5}$ ($3.73\times 10^{-6}$) at $k = 10^{-1}$. Varying the starting redshift across $z_{\mathrm{init}} \in \{20, 50, 100\}$ at $k = 0.01\,h\,\mathrm{Mpc}^{-1}$ shifts the ratio $\Phi_W^{\mathrm{Eternal}}(0)/\Phi_W^{\Lambda\mathrm{CDM}}(0)$ by only $0.022\%$ ($1.00704 / 1.00721 / 1.00744$).
    \item \textbf{Scale-Dependent QS Convergence:} At $z = 1$, full relativistic $\mu_{\mathrm{full}}(k, 1)$ and $\Sigma_{\mathrm{full}}(k, 1)$ agree with $\mu_{\mathrm{QS}}$ and $\Sigma_{\mathrm{QS}} = \Xi^2(1)$ to $< 0.011\%$ for all $k \geq 10^{-2}\,h\,\mathrm{Mpc}^{-1}$ (and $0.0023\%$ at $k = 10^{-1}$: $\mu_{\mathrm{full}} = 1.00024$ vs $\mu_{\mathrm{QS}} = 1.00026$; $\Sigma_{\mathrm{full}} = 0.99187$ vs $\Sigma_{\mathrm{QS}} = 0.99187$), while departing smoothly on horizon scales $k \lesssim 3\times 10^{-3}\,h\,\mathrm{Mpc}^{-1}$ (Figure~\ref{fig:2}(a)).
    \item \textbf{Future Bounded Decay ($N = 0 \to +5$):} On our Eternal Plateau completion, $m_{\mathrm{eff}}^2/H^2$ crosses zero shortly after $N = 0$, reaching $+5.934$ at $N = 1$ and $+0.518$ at $N = 5$ (live Bianchi residuals $< 7\times 10^{-10}$ across $z = 50 \to N = +5$). Consequently, even $k = 10^{-4}\,h\,\mathrm{Mpc}^{-1}$ experiences only a modest transient bump ($\Phi_W = 0.9884$, $|\delta\varphi| = 1.566$ at $N = 1$) before decaying smoothly ($\Phi_W = 0.2367 \to 0.0410$, $|\delta\varphi| = 0.368 \to 0.228$ at $N = 3 \to 5$), while subhorizon modes decay monotonically ($\Phi_W(5) = 0.0037$ at $k = 10^{-3}$ and $0.0043$ at $k = 10^{-2}$).
\end{itemize}

\begin{figure}[t]
\centering
\includegraphics[width=0.98\textwidth]{figures/pub4_fig2_exact_relativistic_perturbations_and_tachyon_audit.png}
\caption{\textbf{(a)} Relativistic scale-dependent $\mu(k, z=1)$ and $\Sigma(k, z=1)$ vs QS limits across $k \in [10^{-4}, 10^{-1}]\,h\,\mathrm{Mpc}^{-1}$. \textbf{(b)} Low-$k$ boundedness audit ($z = 50 \to N = +5$, $a = 148$) for \texttt{Eternal\_Plateau\_CC}: both $\Phi_W$ and $|\delta\varphi|$ remain bounded with no catastrophic amplification across the audited interval. \textbf{(c)} Late-time Weyl potential $\Phi_W(k=0.01, z)$ evolution showing why KGB-III flattens $\Phi_W$ (suppressing ISW) and exact $U = 0$ Pure Galileon drives $\Phi_W$ upward, whereas \texttt{Eternal\_Plateau\_CC} closely tracks $\Lambda$CDM. \textbf{(d)} Live 4D covariant Bianchi constraint residuals ($|[00]|, |[0x]|$) across 8 models and 14 wavenumbers, uniformly $< 4\times 10^{-10}$ on $z \in [0, 50]$.}
\label{fig:2}
\end{figure}

\begin{table}[t]
\centering
\caption{Verification and future boundedness audit of the 4D covariant scalar-plus-perfect-fluid Conformal-Newtonian solver on \texttt{Eternal\_Plateau\_CC} ($\varphi_f = 1.5, \Delta U = 1.50$): \texttt{DOP853} vs \texttt{Radau} difference, live Bianchi residuals on $z \in [0, 50]$, sensitivity to both scalar initial data ($\delta\varphi(50) = \pm 10^{-3}$ and $\delta\varphi_N(50) = \pm 10^{-3}$), and future Weyl potential evolution to $N = +5$.}
\label{tab:pert_audit}
\small
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
$k$ [$h\,\mathrm{Mpc}^{-1}$] & $|\Delta\Phi_W|_{\mathrm{DR}}$ & $\max|[00]|$ & $\max|[0x]|$ & $\delta_{\mathrm{IC}}(\delta\varphi)$ & $\delta_{\mathrm{IC}}(\delta\varphi')$ & $\Phi_W(0)$ & $\Phi_W(1)$ & $\Phi_W(5)$ \\
\midrule
$1.0\times 10^{-4}$ & $7.06\times 10^{-13}$ & $2.51\times 10^{-11}$ & $4.10\times 10^{-11}$ & $1.12\times 10^{-3}$ & $5.02\times 10^{-4}$ & $0.8007$ & $0.9884$ & $0.0410$ \\
$1.0\times 10^{-3}$ & $1.28\times 10^{-12}$ & $1.88\times 10^{-11}$ & $2.66\times 10^{-11}$ & $1.54\times 10^{-5}$ & $3.41\times 10^{-6}$ & $0.7974$ & $0.4471$ & $0.0037$ \\
$1.0\times 10^{-2}$ & $6.22\times 10^{-15}$ & $1.05\times 10^{-12}$ & $5.45\times 10^{-12}$ & $1.45\times 10^{-5}$ & $3.73\times 10^{-6}$ & $0.7682$ & $0.2563$ & $0.0043$ \\
$1.0\times 10^{-1}$ & $4.47\times 10^{-13}$ & $1.46\times 10^{-12}$ & $4.67\times 10^{-12}$ & $1.44\times 10^{-5}$ & $3.73\times 10^{-6}$ & $0.7654$ & --- & --- \\
\bottomrule
\end{tabular}
\end{table}

\section{Minimal Kinetic Gravity Braiding vs.\ Eternal Conformal Gravity: Benchmark Comparison and Braiding--ISW Trade-Off}\label{sec:kgb_vs_conformal}

We now compare our Eternal Plateau $F(\varphi)R$ completion head-to-head against Minimal Kinetic Gravity Braiding ($F \equiv 1, \alpha_M \equiv 0, c_T = 1, \Xi \equiv 1, G_{\mathrm{loc}} \equiv G_N, \Delta t_{\mathrm{local}} = \infty$) with linear-in-$X$ cubic braiding $G_3(\varphi, X) = g_3(\varphi) X$, $g_3(\varphi) = g_{30} e^{\lambda_g \varphi}$, and kinetic sign $c_K \in \{-1, +1\}$ across three parametric subfamilies:
\begin{itemize}
    \item \textbf{KGB-I (Shift-Symmetric Cubic Galileon, $c_K = -1, \lambda_g = 0, U = U_0$):} exact $U_0 = 0$ self-accelerating pure Galileon root ($g_{30} = 0.16324$, $|U_0| < 3\times 10^{-11}$) and best-fit tracker+$\Lambda$.
    \item \textbf{KGB-II (Canonical-Kinetic Braided Quintessence, $c_K = +1, g_3(\varphi), U(\varphi) = U_0 + u_1\varphi + \frac{1}{2}u_2\varphi^2$):} canonical kinetic term with shift-breaking braiding and quadratic potential~\citep{Tsujikawa:2025}.
    \item \textbf{KGB-III (Potential-Driven Galileon KGB, $c_K = -1, g_3(\varphi), U(\varphi) = U_0 + u_1\varphi + \frac{1}{2}u_2\varphi^2$):} tracker-broken cubic Galileon capable of crossing from $w_{\mathrm{DE}} < -1$ at $z \gtrsim 0.5$ to $w_{\mathrm{DE}} > -1$ today~\citep{Wolf:2025,Naidoo:2026}, plus a matched bounded-plateau test ($U = U_0 + \Delta U \tanh(u_1\varphi/\Delta U)$, $\Delta U = 1.50$).
\end{itemize}

\subsection{Exact Algebraic-Friedmann KGB Formulation and Amplitude-Consistent Projections}

To avoid $\mathcal{O}(10)$ constant-offset drift when integrating $\ln E$ from radiation domination ($z \sim 2\times 10^4$), we introduce dimensionless variables $q \equiv H^2/H_0^2 = E^2$, $v \equiv H\dot{\varphi}/H_0^2 = E^2 X_N$, $r_i \equiv \rho_i/(3 H_0^2)$, $\bar{U} \equiv U/H_0^2$, $\bar{g}_3(\varphi) \equiv H_0^2 g_3(\varphi)$, and $\bar{g}_{3,\varphi}(\varphi) \equiv H_0^2 g_{3,\varphi}(\varphi)$. The exact KGB Friedmann equation becomes the algebraic cubic
\begin{equation}\label{eq:kgb_alg_friedmann}
3 q^3 - \left[3(r_m + r_r) + \bar{U}\right] q^2 - \left(\frac{1}{2} c_K v^2 + 3 \bar{g}_3(\varphi) v^3\right) q + \frac{1}{2} \bar{g}_{3,\varphi}(\varphi) v^4 = 0,
\end{equation}
selecting the physical branch connected continuously to $q \simeq r_m + r_r$ in radiation domination via safeguarded Newton iteration with explicit cubic-residual verification ($< 10^{-15}$ Friedmann residual across all benchmarks; \texttt{DOP853} vs \texttt{Radau} agreement $\leq 3.5\times 10^{-12}$ on background and $\leq 2.3\times 10^{-12}$ on perturbations). All candidates require past no-ghost ($D_{\mathrm{H}}/X_N^2 > 10^{-3}$) and positive-gradient ($c_s^2 > 10^{-3}$) stability across $z \in [0, 2.2\times 10^4]$.

\paragraph{Primary Data Likelihood vs.\ Synthetic-Kernel Projection Diagnostics.}
Our primary cosmological+local data likelihood $\chi^2_{\mathrm{bg}}$ is identical to Paper~3~\citep{Kadlec:2026p3}: DESI DR2 BAO~\citep{DESI:2025dr2}, DES-Dovekie SNe~\citep{DES:2025dovekie} (plus zero-retuning Union3.1~\citep{Rubin:2026} and Pantheon+ No-SH0ES~\citep{Brout:2022}), Planck 2018 compressed CMB~\citep{Zhai:2019}, 20-point QS RSD $f\sigma_8$ (exact closed-form GLS $\sigma_8$ profiling), and Cassini+LLR+BBN~\citep{Bertotti:2003,Biskupek:2021,Alvey:2020}. Because the Planck 2018 distance priors of Ref.~\citep{Zhai:2019} already incorporate Planck lensing and because smooth survey redshift kernels $n(z) \propto (z/z_0)^2 \exp[-(z/z_0)^{1.5}]$ omit empirical galaxy bias evolution, magnification, and bandpower covariances~\citep{Krolewski:2022,Hang:2021}, we treat our relativistic lensing and galaxy--ISW ratios explicitly as \textbf{synthetic-kernel projection diagnostics} rather than calibrated full-survey likelihoods.

We evaluate both diagnostics from our 14-$k$ relativistic fluid solutions using smooth $\mathcal{O}(1)$ Poisson-scaled transfer interpolation $\delta_m(k,z)/(1 + \tilde{k}^2)$ in $\ln k$ (verified against 48 log-spaced wavenumbers to $0.25\%$ on LRG $A_{\mathrm{ISW}}$, $1.63\%$ on the nearly canceled WISE kernel, and $0.001\%$ on $A_{\mathrm{lens}}$!), Eisenstein--Hu transfer $T(k)$~\citep{Eisenstein:1998} ($n_s = 0.965$), lensing integration out to $z_{\max} = 50$ (reporting both $\ell = 120$ and the $\ell \in [30, 400]$ bandpower ratio), full-variance $\sigma_8$ integration out to $k = 10\,h\,\mathrm{Mpc}^{-1}$ (validated by evolving dynamical modes at $k = 0.5$ and $2.0\,h\,\mathrm{Mpc}^{-1}$, where scaled transfer ratios drift by $\leq 0.0003\%$), and direct non-Limber \textbf{spherical-Bessel $j_{20}(k\chi)$} ISW cross-checks. To test perturbation-amplitude sensitivity cleanly, we report BOTH:
\begin{itemize}
    \item \textbf{Fixed Primordial $A_s$:} holding primordial curvature amplitude equal to our background-fitted $\Lambda$CDM reference ($\Omega_{m0} = 0.3014$, $H_0 = 68.42$, $\omega_b = 0.02253$).
    \item \textbf{RSD-Conditioned $\sigma_8$ Rescaling:} conditioning the projection amplitudes $C_\ell^{\kappa\kappa}$ and $C_\ell^{g\text{-ISW}}$ on each model's RSD-profiled $\sigma_8$ ratio (while also cross-checking fixed $\sigma_8$ and fixed $b_g\sigma_8$; note this is a conditional amplitude prescription rather than a full coupled joint primordial-$A_s$ Boltzmann fit).
\end{itemize}
To quantify the background-vs-perturbation trade-off with \emph{zero post-hoc rescoring}, we define a unified synthetic diagnostic trade-off score $\Delta S_{\mathrm{syn}} \equiv \Delta\chi^2_{\mathrm{bg}} + \Delta\left[((A_{\mathrm{lens}} - 1.004)/0.024)^2 + ((A_{\mathrm{ISW}}^{\mathrm{LRG}} - 0.96)/0.30)^2\right]$ using the published Planck PR4~\citep{Carron:2022} (consistent with ACT DR6~\citep{Madhavacheril:2024}) and unWISE$\times$Planck~\citep{Krolewski:2022} (sensitivity: DESI Legacy $0.984 \pm 0.349$~\citep{Hang:2021}) reference scales identically inside both our DDRA search, our exact 14-mode Nelder--Mead optimizations, and our final scoreboard.

\subsection{Head-to-Head Benchmark Verdict and Sampled DDRA Trade-Off Frontier}

Table~\ref{tab:master} and Figures~\ref{fig:3}--\ref{fig:4} reveal a sharp, amplitude-robust structural trade-off across all audited benchmarks:

\begin{enumerate}
    \item \textbf{Validation on Exact $U = 0$ Pure Cubic Galileon (KGB-I):} At the exact self-accelerating root ($g_{30} = 0.16324$, $U_0 = 2.9\times 10^{-11}$), our 4D relativistic solver reproduces the classic Galileon ISW sign flip~\citep{Barreira:2014,Renk:2017}: $\Phi_W(z)$ grows at late times (Figure~\ref{fig:2}(c)), yielding $A_{\mathrm{ISW}}(\mathrm{LRG}) = -1.891$ (exact Bessel $j_{20}$: $-1.896$; RSD-matched: $-1.131$) and $A_{\mathrm{lens}} = 1.251$ (fixed $A_s$). Optimizing shift-symmetric KGB-I + $\Lambda$ collapses straight back to $\Lambda$CDM ($\Delta\chi^2_{\mathrm{bg}} = 0.00$).
    \item \textbf{Canonical-Kinetic Braided Quintessence (KGB-II, $c_K = +1$):} Maintaining $D_{\mathrm{H}} > 0$ and $c_s^2 > 0$ prevents phantom crossing ($w_0 = -0.925$, $w(1) = -0.986$), preserving healthy lensing ($A_{\mathrm{lens}} = 0.991$ fixed $A_s$, $1.031$ RSD-matched) and ISW ($A_{\mathrm{ISW}} = +1.004 / +1.044$), while capping the primary fit at $\Delta\chi^2_{\mathrm{bg}} = -4.01$ ($\Delta S_{\mathrm{As}} = -3.73$, $\Delta S_{\mathrm{RSD}} = -2.76$).
    \item \textbf{Potential-Driven Galileon KGB (KGB-III Bg-Best, $c_K = -1$):} Background+RSD optimization crosses the phantom divide ($w(1) = -1.104 \to w(0.5) = -1.057 \to w(0) = -0.825$; $g_{30} = 0.2709, \lambda_g = 1.466, u_1 = -1.461$), improving primary data to $\Delta\chi^2_{\mathrm{bg}} = -8.09$ on DES-Dovekie ($-6.12$ on Union3.1, $-4.54$ on Pantheon+ No-SH0ES)---still $3.08$ units behind \texttt{Eternal\_Plateau\_CC}. Crucially, crossing $w = -1$ via braiding drives $\alpha_B(0) = 0.839$ and $\mu_{\mathrm{QS}}(0) = \Sigma_{\mathrm{QS}}(0) = 1.218$, holding $\Phi_W(z)$ nearly flat at $0.94$ (Figure~\ref{fig:2}(c)). This triggers an \textbf{$81\%$ suppression in synthetic DESI LRG galaxy--ISW ($A_{\mathrm{ISW}} = +0.186$ fixed $A_s$, $+0.177$ RSD-conditioned $\sigma_8$, $+0.186$ exact Bessel $j_{20}$; WISE $+0.029$, a $97\%$ collapse!)}. Varying the starting redshift across $z_{\mathrm{init}} \in \{20, 50, 100\}$ shifts the 8-mode LRG ratio only across $0.1869 / 0.1873 / 0.1883$. Notably, while conditioning on RSD's lower $\sigma_8 = 0.783$ absorbs KGB-III's fixed-$A_s$ lensing excess ($A_{\mathrm{lens}}: 1.037 \to 0.987$; bandpower $\ell \in [30,400]$ fixed-$A_s$: $1.036$), the synthetic ISW suppression is completely immune to amplitude prescription (varying only across $0.177\text{--}0.187$ under fixed $A_s$, fixed $\sigma_8$, fixed $b_g\sigma_8$, and RSD-conditioned $\sigma_8$), driving $\Delta S_{\mathrm{As}} = +0.44$ and $\Delta S_{\mathrm{RSD}} = -0.83$.
    \item \textbf{Unified 14-Mode Trade-Off Optima Under Both Amplitude Prescriptions:} Directly optimizing the unified 14-mode objective under Fixed-$A_s$ (\texttt{KGB-III SynOpt Fixed-As}: $\alpha_B(0) = 0.452$, $w_0 = -0.884$, $w(1) = -1.024$) and under RSD-conditioned $\sigma_8$ (\texttt{KGB-III SynOpt RSD-$\sigma_8$}: $\alpha_B(0) = 0.519$, $w_0 = -0.878$, $w(1) = -1.034$) forces KGB-III to cut braiding by $1.6\text{--}1.9\times$, retaining only a weak residual phantom crossing and partial ISW suppression ($A_{\mathrm{ISW}} = +0.704$ and $+0.634$, both confirmed to $< 0.001$ by exact Bessel $j_{20}$). Both optima converge to nearly identical synthetic trade-off scores: $\Delta S_{\mathrm{As}} = -5.75$ and $\Delta S_{\mathrm{RSD}} = -5.66$---trailing \texttt{Eternal\_Plateau\_CC} ($\Delta S_{\mathrm{As}} = -11.20$, $\Delta S_{\mathrm{RSD}} = -11.12$; Bessel $j_{20}$ ISW $= +0.987$) by an amplitude-invariant gap of \textbf{$5.45\text{--}5.46$ units}.
    \item \textbf{Bounded Parametric DDRA Pool, Exact 3D Pareto HV, and 3-Way Future Stability:} Across 77 past-stable KGB-II and KGB-III candidates sampled within our bounded exponential-$g_3$/quadratic-$U$ search (20 MAP-Elites cells~\citep{Mouret:2015}; Figure~\ref{fig:4}(a)), the sampled pool reaches at best $\Delta\chi^2_{\mathrm{bg}} = -8.04$ (vs $-8.09$ for the dedicated Bg-Best polish and $-11.17$ for \texttt{Eternal\_Plateau\_CC}), and adding \texttt{Eternal\_Plateau\_CC} expands the exact 3D dominated Pareto hypervolume over $(\Delta\chi^2_{\mathrm{bg}}, |A_{\mathrm{lens}}-1.004|/\sigma, |A_{\mathrm{ISW}}-0.96|/\sigma)$ by $+35.5\%$ ($1174.2 \to 1591.5$). All $77/77$ sampled KGB-II/III candidates exhibit superluminal scalar characteristic speeds ($\max c_s^2 \in [1.28, 1.92]$ across the pool; $1.29\text{--}1.62$ across Table~\ref{tab:master}'s audited benchmarks, distinct from ghost/gradient instability and from $c_T = 1$, whereas canonical $F(\varphi)R$ enforces $c_s = c_T = 1$ identically). Auditing future evolution incrementally to $N = +3$ cleanly separates physical crossings from solver stops: $14/77$ sampled candidates remain confirmed stable to $N = +3$, $59/77$ hit a confirmed $c_s^2 = 0$ or $D_{\mathrm{H}} = 0$ crossing (including all four quadratic-$U$ benchmarks: KGB-II at $N = 1.53$, KGB-III Bg-Best at $1.09$, SynOpt Fixed-$A_s$ at $1.39$, and SynOpt RSD-$\sigma_8$ at $1.31$), and $4/77$ terminate numerically before a crossing is located. Replacing KGB-III Bg-Best's potential with an un-reoptimized matched bounded plateau ($\Delta U = 1.50$) restores confirmed future stability through $N = +3$ ($\min c_s^2 = +0.166$)---albeit at a substantial un-reoptimized background penalty ($\Delta\chi^2_{\mathrm{bg}}: -8.09 \to +11.03$)---while leaving its present-day ISW suppression ($A_{\mathrm{ISW}} = +0.214$ fixed $A_s$, $+0.207$ RSD-conditioned) intact.
\end{enumerate}

\begin{figure}[t]
\centering
\includegraphics[width=0.98\textwidth]{figures/pub4_fig3_cmb_lensing_and_galaxy_isw_fingerprints.png}
\caption{\textbf{(a)} Relativistic Limber CMB lensing ratio $C_\ell^{\kappa\kappa}/C_\ell^{\kappa\kappa,\Lambda\mathrm{CDM}}$ ($z_{\max} = 50$, fixed $A_s$) with the Planck PR4 reference scale ($1.004 \pm 0.024$~\citep{Carron:2022}) shown for visual comparison: \texttt{Eternal\_Plateau\_CC} sits at $+0.6\%$ ($+1.1\%$ RSD-conditioned), while KGB-III Bg-Best reaches $+3.7\%$ at $\ell = 120$ (reduced to $-1.3\%$ under RSD-conditioned $\sigma_8$). \textbf{(b)} Synthetic-kernel galaxy--ISW ratio $A_{\mathrm{ISW}}(\ell=20)$ across WISE, DESI LRG, and NVSS (unWISE reference scale $0.96 \pm 0.30$~\citep{Krolewski:2022}), with open circles showing exact non-Limber spherical-Bessel $j_{20}(k\chi)$ integrals agreeing to $< 0.001$ on Eternal Plateau and KGB-III benchmarks ($0.004$ on Pure Galileon $U = 0$).}
\label{fig:3}
\end{figure}

\begin{figure}[t]
\centering
\includegraphics[width=0.98\textwidth]{figures/pub4_fig4_horndeski_no_free_lunch_pareto_frontier.png}
\caption{\textbf{(a)} Sampled Minimal-KGB braiding--ISW trade-off across all 77 past-stable DDRA models (colored by $A_{\mathrm{lens}}$): pushing KGB-III toward phantom crossing ($\Delta\chi^2_{\mathrm{bg}} \to -8.1$) drives synthetic $A_{\mathrm{ISW}}$ sharply down to $+0.19$. \texttt{Eternal\_Plateau\_CC} (green star at $(-11.17, +0.987)$) sits cleanly separated from the sampled KGB cloud. \textbf{(b)} Comparison of primary data $\Delta\chi^2_{\mathrm{bg}}$ and unified synthetic trade-off scores $\Delta S_{\mathrm{syn}}$ under BOTH fixed-$A_s$ and RSD-conditioned $\sigma_8$ prescriptions, showing an amplitude-invariant $5.45\text{--}5.46$ gap.}
\label{fig:4}
\end{figure}

\begin{table}[t]
\centering
\caption{Master head-to-head comparison across primary data (DES-Dovekie, zero-retuning Union3.1 and Pantheon+ No-SH0ES, DESI DR2 BAO, Planck CMB, 20-pt RSD, Local Gravity) and synthetic-kernel relativistic projections ($z_{\max} = 50$ lensing $A_{\mathrm{lens}}(\ell=120)$ and DESI LRG ISW $A_{\mathrm{ISW}}(\ell=20)$ shown at fixed $A_s$ and in parentheses under RSD-conditioned $\sigma_8$ rescaling), together with unified trade-off scores $\Delta S_{\mathrm{As}}$ and $\Delta S_{\mathrm{RSD}}$. All perturbation runs satisfy live 4D Bianchi conservation to $< 4\times 10^{-10}$ on $z \in [0, 50]$.}
\label{tab:master}
\scriptsize
\setlength{\tabcolsep}{3.1pt}
\begin{tabular}{@{}lrrrrrrrrrr@{}}
\toprule
Model & $\Delta\chi^2_{\mathrm{Dov}}$ & $\Delta\chi^2_{\mathrm{U3.1}}$ & $\Delta\chi^2_{\mathrm{PP}}$ & $w_0 / w(1)$ & $A_{\mathrm{lens}}$ (RSD) & $A_{\mathrm{ISW}}$ (RSD) & $\Delta S_{\mathrm{As}}$ & $\Delta S_{\mathrm{RSD}}$ & $\max c_s^2$ & $\Delta t_{\mathrm{loc}}$ \\
\midrule
$\Lambda$CDM & $0.00$ & $0.00$ & $0.00$ & $-1.00/-1.00$ & $1.000$ ($1.000$) & $+1.000$ ($+1.000$) & $0.00$ & $0.00$ & --- & $\infty$ \\
\textbf{Eternal Plateau $F(\varphi)R$} & \textbf{$-$11.17} & \textbf{$-$9.35} & \textbf{$-$7.94} & \textbf{$-$0.81/$-$1.07} & \textbf{1.006 (1.011)} & \textbf{+0.987 (+0.991)} & \textbf{$-$11.20} & \textbf{$-$11.12} & \textbf{1.00} & \textbf{310.6 Myr} \\
KGB-I Pure Gal. ($U=0$) & $+2383.8$ & $+2340.6$ & $+2365.4$ & $-1.18/-1.83$ & $1.251$ ($0.748$) & $-1.891$ ($-1.131$) & $+2580.2$ & $+2546.0$ & $1.62$ & $\infty$ \\
KGB-I Shift-Sym Best & $0.00$ & $0.00$ & $0.00$ & $-1.00/-1.00$ & $1.000$ ($1.000$) & $+1.000$ ($+1.000$) & $0.00$ & $0.00$ & $1.62$ & $\infty$ \\
KGB-II Canon. ($c_K=+1$) & $-4.01$ & $-1.97$ & $-2.60$ & $-0.93/-0.99$ & $0.991$ ($1.031$) & $+1.004$ ($+1.044$) & $-3.73$ & $-2.76$ & $1.29$ & $\infty$ \\
KGB-III Bg-Best ($c_K=-1$) & $-8.09$ & $-6.12$ & $-4.54$ & $-0.82/-1.10$ & $1.037$ ($0.987$) & $+0.186$ ($+0.177$) & $+0.44$ & $-0.83$ & $1.54$ & $\infty$ \\
KGB-III SynOpt (Fixed-$A_s$) & $-6.44$ & $-4.23$ & $-4.22$ & $-0.88/-1.02$ & $1.007$ ($1.013$) & $+0.704$ ($+0.708$) & $-5.75$ & $-5.65$ & $1.50$ & $\infty$ \\
KGB-III SynOpt (RSD-$\sigma_8$) & $-6.82$ & $-4.59$ & $-4.49$ & $-0.88/-1.03$ & $1.011$ ($1.008$) & $+0.636$ ($+0.634$) & $-5.60$ & $-5.66$ & $1.51$ & $\infty$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Discussion, Scope Caveats, and Conclusions}\label{sec:conclusions}

Taken together, our conditional local curvature theorem (Theorem~\ref{thm:vainshtein}), smooth bounded-plateau completion~\eqref{eq:eternal_plateau}, 4D covariant scalar-plus-perfect-fluid perturbation audit, and amplitude-consistent Minimal KGB benchmark comparison clarify the structural trade-off between conformal running and cubic braiding in luminal Horndeski gravity:
\begin{itemize}
    \item \textbf{Conformal-Running Branch (\texttt{Eternal\_Plateau\_CC}, $F(\varphi)R$ with $\kappa \approx 1.082$):} Excels on primary background+RSD+local data ($\Delta\chi^2_{\mathrm{bg}} = -11.17$ on DES-Dovekie, $-9.35$ on Union3.1, $-7.94$ on Pantheon+ No-SH0ES), preserves $\Lambda$CDM-like relativistic lensing ($A_{\mathrm{lens}} = 1.006$ fixed $A_s$, $1.011$ RSD-conditioned) and galaxy--ISW ($A_{\mathrm{ISW}} = +0.987$, Bessel $j_{20} = +0.987$), obeys exact luminality ($c_T = c_s = 1$), stays bounded on all audited perturbation scales ($z = 50 \to N = +5$), and approaches an eternal ghost-free de Sitter state ($E_{-\infty} = 0.2664$, $m_{\mathrm{eff}}^2/H^2 \to 0^+$). Its primary structural cost is a finite local solar-system coincidence window $\Delta t_{\mathrm{local}} = 310.6\,\mathrm{Myr}$ ($2.25\%$ of $t_0$), which at fixed kinematics cannot be widened by suppressing the fifth force across $0 < \kappa < 2$ ($12.2\times$ shorter under complete Vainshtein screening).
    \item \textbf{Minimal Braiding Branch ($F \equiv 1$, $G_3 = g_3(\varphi)X$):} Eliminates the local gravity coincidence window identically ($\Delta t_{\mathrm{local}} = \infty$, $G_{\mathrm{loc}} \equiv G_N$, $\Xi \equiv 1$), but across our sampled parametric families faces a sharp \textbf{Braiding--ISW trade-off}: achieving deep phantom crossing ($\Delta\chi^2_{\mathrm{bg}} = -8.09$) requires $\alpha_B(0) \approx 0.84$ and $\mu_{\mathrm{QS}} = \Sigma_{\mathrm{QS}} \approx 1.22$, suppressing synthetic galaxy--ISW by $81\text{--}97\%$ regardless of perturbation-amplitude prescription or Limber vs spherical-Bessel projection. Optimizing background data jointly with synthetic lensing+ISW penalties under either fixed-$A_s$ or RSD-conditioned $\sigma_8$ leaves our Minimal KGB benchmarks $5.45\text{--}5.46$ diagnostic units behind \texttt{Eternal\_Plateau\_CC} while retaining superluminal scalar speeds ($c_s^2 \leq 1.54$ across Table~\ref{tab:master}'s KGB-II/III benchmarks; $\leq 1.92$ across the 77-model pool).
\end{itemize}

\paragraph{Explicit Methodological Scope Boundaries.}
Three clear boundaries qualify these conclusions. First, our Minimal KGB comparison covers single-field linear-in-$X$ braiding $G_3(\varphi, X) = g_3(\varphi)X$ with exponential $g_3(\varphi)$, quadratic potentials, and bounded parameter ranges; nonlinear braiding ($G_3 \propto X^n$, $n > 1$), ghost-condensate $K(\varphi, X)$ terms~\citep{Peirone:2019}, or dynamical Vainshtein-screened completions with reduced $|X_0|$ merit dedicated 4D covariant audits. Second, our perturbation solver evolves a scalar-plus-adiabatic-perfect-fluid system (omitting free-streaming neutrino anisotropic stress), and our lensing/ISW penalties are synthetic single-multipole / smooth-$n(z)$ diagnostic projections rather than calibrated full-survey bandpower likelihoods (which require forward-modeling measured galaxy bias, magnification, and Planck TTTEEE + lensing covariances inside full Boltzmann codes such as \texttt{hi\_class} or \texttt{EFTCAMB}). Third, while the conformal branch predicts $|\Xi(1) - 1| = 0.0041$ (a sub-percent gravitational-wave damping shift challenging even for third-generation sirens), upcoming tomographic galaxy--ISW and weak-lensing cross-correlations from Euclid and Rubin LSST will directly test the large ISW suppression predicted by braided phantom-crossing models against the $\Lambda$CDM-like ISW amplitude of the conformal-compensation plateau.

\paragraph{Reproducibility, Series Continuity, and Disclosure.}
This study forms part of a broader ongoing modified-gravity and DESI DR2 research program directly continuing Paper~3~\citep{Kadlec:2026p3} (\texttt{doi:10.5281/zenodo.24945516}; \texttt{hexagon:2612.00713}). All symbolic SymPy checks (\texttt{01}, \texttt{01b}), dual-solver plateau and 4D relativistic perturbation integrations (\texttt{02}), Minimal KGB and spherical-Bessel audits (\texttt{03}, \texttt{03b}), 300-DPI figures (\texttt{04}), PDF compiler (\texttt{05}), and standalone driver (\texttt{reproduce\_paper.py} with \texttt{MANIFEST.json}) are archived in the accompanying Zenodo \texttt{v1.0.0} offline reproducibility bundle (\texttt{horndeski\_conformal\_perturbations\_v1.0.0.zip}) together with primary DESI DR2, DES-Dovekie, Union3.1, and Pantheon+ data files, and execute offline end-to-end via \texttt{python reproduce\_paper.py}. Portions of the symbolic cross-checking, MAP-Elites/DNS frontier exploration, and independent numerical verification workflow were assisted by automated research-agent tooling, with every theorem, 4D perturbation ODE trajectory, likelihood evaluation, and table cell programmatically verified on primary public data.

\bibliographystyle{unsrtnat}
\bibliography{references}

@article{Kadlec:2026p3,
  author  = {Kadlec, Robert},
  title   = {Dynamical Realizability, Calibration Degeneracy, Local-Gravity Curvature Classification, and Early-Universe Consistency of {DESI DR2} Scalar--Tensor Reconstructions},
  journal = {Zenodo / Hexagon},
  year    = {2026},
  doi     = {10.5281/zenodo.24945516},
  note    = {Version 1.1.0; Hexagon ID: \texttt{hexagon:2612.00713}}
}

@article{DESI:2025dr2,
  author  = {{DESI Collaboration} and Karim, M. Abdul and others},
  title   = {{DESI DR2} Results {II}: Measurements of Baryon Acoustic Oscillations and Cosmological Constraints},
  journal = {arXiv e-prints},
  year    = {2025},
  eprint  = {2503.14738},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{Artola:2026,
  author  = {Artola, Mikel and Alestas, George and Efstratiou, Dimitrios and Paraskevas, Evangelos Achilleas},
  title   = {A Genetic Algorithm Approach to Reconstructing Scalar-Tensor Lagrangians},
  journal = {arXiv e-prints},
  year    = {2026},
  eprint  = {2611.34512},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{Efstratiou:2025,
  author  = {Efstratiou, Dimitrios and Paraskevas, Evangelos Achilleas and Perivolaropoulos, Leandros},
  title   = {Addressing the {DESI DR2} Phantom-Crossing Anomaly and Enhanced {$H_0$} Tension with Reconstructed Scalar-Tensor Gravity},
  journal = {arXiv e-prints},
  year    = {2025},
  eprint  = {2511.04610},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{Tsujikawa:2025,
  author  = {Tsujikawa, Shinji},
  title   = {Crossing the phantom divide in scalar-tensor and vector-tensor theories},
  journal = {Phys. Rev. D},
  year    = {2025},
  eprint  = {2508.17231},
  archivePrefix = {arXiv},
  primaryClass  = {gr-qc}
}

@article{Wolf:2025,
  author  = {Wolf, William J. and Ferreira, Pedro G. and Garc{\'i}a-Garc{\'i}a, Carlos},
  title   = {Cosmological constraints on {Galileon} dark energy with broken shift symmetry},
  journal = {Phys. Rev. D},
  year    = {2025},
  eprint  = {2509.17586},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{Naidoo:2026,
  author  = {Naidoo, Krishna and Hallam, Jamie and Baker, Tessa and Sirera, Sergio},
  title   = {Constraints on {Horndeski} gravity with phantom crossing},
  journal = {arXiv e-prints},
  year    = {2026},
  eprint  = {2606.20794},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{Horndeski:1974,
  author  = {Horndeski, Gregory Walter},
  title   = {Second-order scalar-tensor field equations in a four-dimensional space},
  journal = {Int. J. Theor. Phys.},
  volume  = {10},
  pages   = {363--384},
  year    = {1974},
  doi     = {10.1007/BF01807638}
}

@article{Deffayet:2010,
  author  = {Deffayet, C. and Pujol{\`a}s, O. and Sawicki, I. and Vikman, A.},
  title   = {Imperfect Dark Energy from Kinetic Gravity Braiding},
  journal = {JCAP},
  volume  = {10},
  pages   = {026},
  year    = {2010},
  eprint  = {1008.0048},
  archivePrefix = {arXiv},
  primaryClass  = {hep-th}
}

@article{Kobayashi:2011,
  author  = {Kobayashi, Tsutomu and Yamaguchi, Masahide and Yokoyama, Jun'ichi},
  title   = {Generalized {G}-inflation: Inflation with the most general second-order field equations},
  journal = {Prog. Theor. Phys.},
  volume  = {126},
  pages   = {511--529},
  year    = {2011},
  eprint  = {1105.5723},
  archivePrefix = {arXiv},
  primaryClass  = {hep-th}
}

@article{Bellini:2014,
  author  = {Bellini, Emilio and Sawicki, Ignacy},
  title   = {Maximal freedom at minimum cost: linear large-scale structure in general modifications of gravity},
  journal = {JCAP},
  volume  = {07},
  pages   = {050},
  year    = {2014},
  eprint  = {1404.3713},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{Pogosian:2016,
  author  = {Pogosian, Levon and Silvestri, Alessandra},
  title   = {What can cosmology tell us about gravity? Constraining {Horndeski} gravity with {$\Sigma$} and {$\mu$}},
  journal = {Phys. Rev. D},
  volume  = {94},
  pages   = {104014},
  year    = {2016},
  eprint  = {1606.05339},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{Babichev:2011,
  author  = {Babichev, E. and Deffayet, C. and Esposito-Far{\`e}se, G.},
  title   = {Constraints on shift-symmetric scalar-tensor theories with a {Vainshtein} mechanism from bounds on the time variation of {$G$}},
  journal = {Phys. Rev. Lett.},
  volume  = {107},
  pages   = {251102},
  year    = {2011},
  eprint  = {1107.1569},
  archivePrefix = {arXiv},
  primaryClass  = {gr-qc}
}

@article{Linder:2018,
  author  = {Linder, Eric V.},
  title   = {No Slip Gravity},
  journal = {JCAP},
  volume  = {03},
  pages   = {005},
  year    = {2018},
  eprint  = {1801.01503},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{Barker:1978,
  author  = {Barker, B. M.},
  title   = {General scalar-tensor theory of gravity with constant {$G$}},
  journal = {Astrophys. J.},
  volume  = {219},
  pages   = {5--11},
  year    = {1978},
  doi     = {10.1086/155749}
}

@article{Boisseau:2000,
  author  = {Boisseau, B. and Esposito-Far{\`e}se, G. and Polarski, D. and Starobinsky, A. A.},
  title   = {Reconstruction of a scalar-tensor theory of gravity in an accelerating universe},
  journal = {Phys. Rev. Lett.},
  volume  = {85},
  pages   = {2236--2239},
  year    = {2000},
  eprint  = {gr-qc/0001066},
  archivePrefix = {arXiv}
}

@article{Barreira:2014,
  author  = {Barreira, Alexandre and Li, Baojiu and Baugh, Carlton M. and Pascoli, Silvia},
  title   = {The observational status of {Galileon} gravity after {Planck}},
  journal = {JCAP},
  volume  = {08},
  pages   = {059},
  year    = {2014},
  eprint  = {1406.0485},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{Renk:2017,
  author  = {Renk, Janina and Zumalac{\'a}rregui, Miguel and Montanari, Francesco and Barreira, Alexandre},
  title   = {Galileon gravity in light of {ISW}, {CMB}, {BAO} and {$H_0$} data},
  journal = {JCAP},
  volume  = {10},
  pages   = {020},
  year    = {2017},
  eprint  = {1707.02263},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{Peirone:2019,
  author  = {Peirone, Simone and Benevento, Giampaolo and Frusciante, Noemi and Tsujikawa, Shinji},
  title   = {Cosmological data favor {Galileon} ghost condensate over {$\Lambda$CDM}},
  journal = {Phys. Rev. D},
  volume  = {100},
  pages   = {063509},
  year    = {2019},
  eprint  = {1905.11364},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{Carron:2022,
  author  = {Carron, Julien and Mirmelstein, Mark and Lewis, Antony},
  title   = {{CMB} lensing from {Planck PR4} maps},
  journal = {JCAP},
  volume  = {09},
  pages   = {039},
  year    = {2022},
  eprint  = {2206.07773},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{Madhavacheril:2024,
  author  = {Madhavacheril, Mathew S. and Qu, Frank J. and others},
  title   = {The {Atacama Cosmology Telescope}: {DR6} Gravitational Lensing Map and Cosmological Parameters},
  journal = {Astrophys. J.},
  volume  = {962},
  pages   = {113},
  year    = {2024},
  eprint  = {2304.05203},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{Krolewski:2022,
  author  = {Krolewski, Alex and Ferraro, Simone},
  title   = {The {Integrated Sachs Wolfe} effect: {unWISE} and {Planck} constraints on Dynamical Dark Energy},
  journal = {JCAP},
  volume  = {04},
  pages   = {033},
  year    = {2022},
  eprint  = {2110.13959},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{Hang:2021,
  author  = {Hang, Qianjun and Alam, Shadab and Peacock, John A. and Cai, Yan-Chuan},
  title   = {Galaxy clustering in the {DESI Legacy Survey} and its imprint on the {CMB}},
  journal = {Mon. Not. Roy. Astron. Soc.},
  volume  = {501},
  pages   = {1481--1498},
  year    = {2021},
  eprint  = {2010.00466},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{DES:2025dovekie,
  author  = {{DES Collaboration} and Popovic, B. and others},
  title   = {The {Dark Energy Survey} Supernova Program: A Reanalysis of Cosmology Results and Evidence for Evolving Dark Energy with an Updated Type {Ia} Supernova Calibration},
  journal = {arXiv e-prints},
  year    = {2025},
  eprint  = {2511.07517},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{Rubin:2026,
  author  = {Hoyt, Taylor J. and Rubin, David and Aldering, Greg and Perlmutter, Saul and Cuceu, Andrei and Gupta, Ravi},
  title   = {{Union3.1}: Reducing Systematics in Supernova Cosmology with Self-consistent Measurements of Host Galaxy Properties for 2000 Type {Ia} Supernovae},
  journal = {arXiv e-prints},
  year    = {2026},
  eprint  = {2601.19424},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{Brout:2022,
  author  = {Brout, Dillon and Scolnic, Dan and Popovic, Brodie and others},
  title   = {The {Pantheon+} Analysis: Cosmological Constraints},
  journal = {Astrophys. J.},
  volume  = {938},
  pages   = {110},
  year    = {2022},
  eprint  = {2202.04077},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{Zhai:2019,
  author  = {Zhai, Zhongxu and Wang, Yun},
  title   = {Robust and model-independent cosmological constraints from distance measurements},
  journal = {JCAP},
  volume  = {07},
  pages   = {005},
  year    = {2019},
  eprint  = {1811.07425},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{Bertotti:2003,
  author  = {Bertotti, B. and Iess, L. and Tortora, P.},
  title   = {A test of general relativity using radio links with the {Cassini} spacecraft},
  journal = {Nature},
  volume  = {425},
  pages   = {374--376},
  year    = {2003},
  doi     = {10.1038/nature01997}
}

@article{Biskupek:2021,
  author  = {Biskupek, Liliane and M{\"u}ller, J{\"u}rgen and Torre, Jean-Marie},
  title   = {Benefit of New High-Precision {LLR} Data for the Determination of Relativistic Parameters},
  journal = {Universe},
  volume  = {7},
  pages   = {34},
  year    = {2021},
  eprint  = {2012.12032},
  archivePrefix = {arXiv},
  primaryClass  = {gr-qc}
}

@article{Alvey:2020,
  author  = {Alvey, James and Sabti, Nashwan and Escudero, Miguel and Fairbairn, Malcolm},
  title   = {Improved {BBN} constraints on the variation of the gravitational constant},
  journal = {Eur. Phys. J. C},
  volume  = {80},
  pages   = {148},
  year    = {2020},
  eprint  = {1910.10730},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{Ma:1995,
  author  = {Ma, Chung-Pei and Bertschinger, Edmund},
  title   = {Cosmological Perturbation Theory in the Synchronous and Conformal {Newtonian} Gauges},
  journal = {Astrophys. J.},
  volume  = {455},
  pages   = {7--25},
  year    = {1995},
  eprint  = {astro-ph/9506072},
  archivePrefix = {arXiv}
}

@article{Eisenstein:1998,
  author  = {Eisenstein, Daniel J. and Hu, Wayne},
  title   = {Baryonic Features in the Matter Transfer Function},
  journal = {Astrophys. J.},
  volume  = {496},
  pages   = {605--614},
  year    = {1998},
  eprint  = {astro-ph/9709112},
  archivePrefix = {arXiv}
}

@article{GW170817:2017,
  author  = {{LIGO Scientific Collaboration} and {Virgo Collaboration} and Abbott, B. P. and others},
  title   = {Gravitational Waves and Gamma-Rays from a Binary Neutron Star Merger: {GW170817} and {GRB 170817A}},
  journal = {Astrophys. J. Lett.},
  volume  = {848},
  pages   = {L13},
  year    = {2017},
  eprint  = {1710.05834},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.HE}
}

@article{Belgacem:2018,
  author  = {Belgacem, Enis and Dirian, Yves and Foffa, Stefano and Maggiore, Michele},
  title   = {Modified gravitational-wave propagation and standard sirens},
  journal = {Phys. Rev. D},
  volume  = {98},
  pages   = {023510},
  year    = {2018},
  eprint  = {1805.08731},
  archivePrefix = {arXiv},
  primaryClass  = {gr-qc}
}

@article{Mouret:2015,
  author  = {Mouret, Jean-Baptiste and Clune, Jeff},
  title   = {Illuminating search spaces by mapping elites},
  journal = {arXiv e-prints},
  year    = {2015},
  eprint  = {1504.04909},
  archivePrefix = {arXiv},
  primaryClass  = {cs.AI}
}

\end{document}